\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{needspace,etoolbox}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!45!black]{hyperref}
\usepackage{enumitem}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=3pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\BeforeBeginEnvironment{theorem}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{proposition}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{lemma}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{6\baselineskip}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\CLF}{\operatorname{CLF}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\tl}{\ell_t}
\newcommand{\Cent}{\operatorname{C}}

\hypersetup{pdftitle={Exponential conjugator length in the Leary--Minasyan group},pdfsubject={An annular diagram proof},pdfauthor={}}
\title[Conjugator length in the Leary--Minasyan group]{Exponential conjugator length in the Leary--Minasyan group}
\date{}

\begin{document}
\begin{abstract}
We compute the conjugator length function of the standard index-five
Leary--Minasyan group, which is a CAT$(0)$ group. It is exponential up to
the usual coarse equivalence. This answers the CAT$(0)$ case of a question
of Bridson, Riley, and Sale: the exponential upper bound known for all
CAT$(0)$ groups cannot be improved in general.
The proof uses annular van Kampen diagrams and arithmetic in the Gaussian
integers. An explicit family of conjugate pairs has total representative
length at most $12r+4$, while every conjugator has length at least
$(5^r-\sqrt5)/4$. For the upper bound, the equations carried by the bands
of a reduced annulus give an exponential bound on an abelian connecting
path.
\end{abstract}
\maketitle

\section{Introduction and statement of the result}

The conjugator length function of a finitely generated group records how
long a conjugating element must be, in terms of the lengths of the two
elements it conjugates; the definition is recalled below. A group is
CAT$(0)$ if it acts properly and cocompactly by isometries on a
CAT$(0)$ space. The conjugator length function of every CAT$(0)$ group is
at most exponential \cite[Theorem~III.$\Gamma$.1.12]{BH},
\cite[Theorem~4.7]{BRS}. Bridson, Riley, and Sale
\cite[Open Problem~4.8]{BRS} ask for the best upper bound that holds for
all CAT$(0)$ groups, and for the best one that holds for all biautomatic
groups. We answer the question for CAT$(0)$ groups: the exponential bound
cannot be improved (Corollary~\ref{cor:catzero}). It is attained by the
group
\begin{equation}\label{eq:presentation}
G=\left\langle a,b,t\ \middle|\
 [a,b]=1,\quad
 ta^2b^{-1}t^{-1}=a^2b,\quad
 tab^2t^{-1}=a^{-1}b^2
\right\rangle.
\end{equation}
This is the standard example in the construction of CAT$(0)$ groups that
are not biautomatic by Leary and Minasyan, the group $G_P$ of
\cite[Example~9.4]{LM}.
We use its finite presentation directly. Its CAT$(0)$ property is what
makes Theorem~\ref{thm:main} an answer to the question above, but it is
not an ingredient in the conjugator-length calculation below.

Put $S=\{a,b,t\}$, and write $|g|_S$ for word length with respect to
$S\cup S^{-1}$. If $u,v\in G$ are conjugate, define
\[
 \operatorname{cl}_S(u,v)
 =\min\{\,|c|_S:c^{-1}uc=v\,\}.
\]
The \emph{conjugator length function} is
\[
 \CLF_{G,S}(n)=
 \max\{\,\operatorname{cl}_S(u,v):u\sim v,\ |u|_S+|v|_S\le n\,\}.
\]
The maximum exists because a finitely generated group has finite balls.
We suppress $S$ when the generating set is understood.
The notation is Sale's \cite{Sa}. The function itself is the annular width
function of Brick and Corson \cite[p.~454]{BC}; see
\cite[Section~1.1]{BRS}.

For nonnegative functions $f,g$ on the nonnegative integers, write
$f\preceq g$ if there is an integer $C\ge1$ such that
\[
 f(n)\le Cg(Cn+C)+Cn+C\qquad(n\ge0),
\]
and write $f\simeq g$ if both comparisons hold. Any two finite generating
sets give equivalent conjugator length functions: the word metrics bound
one another by fixed multiplicative constants, both on the input pair
and on a conjugator.

\begin{theorem}\label{thm:main}
For the group \eqref{eq:presentation},
\[
 \CLF_G(n)\simeq 2^n.
\]
More precisely, there is a constant $C>0$ such that
\begin{equation}\label{eq:mainbounds}
 \CLF_G(12r+4)\ge\frac{5^r-\sqrt5}{4}\quad(r\ge1),
 \qquad
 \CLF_G(n)\le C5^n\quad(n\ge1).
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:catzero}
The group $G$ is a \textup{CAT}$(0)$ group with $\CLF_G(n)\simeq2^n$. Hence
the exponential upper bound on the conjugator length functions of
\textup{CAT}$(0)$ groups is optimal up to $\simeq$.
\end{corollary}

\begin{proof}
In the notation of \cite{LM}, $G$ is the group $G(A,L')$ with $L=\Z^2$,
with $A$ the rotation through $\arccos(3/5)$, and with
$L'=L\cap A^{-1}L$. Since $A$ is orthogonal, $G$ is CAT$(0)$ by
\cite[Theorem~1.1(2)]{LM}. Every CAT$(0)$ group $\Gamma$ satisfies
$\CLF_\Gamma(n)\preceq2^n$ by \cite[Theorem~III.$\Gamma$.1.12]{BH}, and
Theorem~\ref{thm:main} shows that $G$ attains this bound.
\end{proof}

Corollary~\ref{cor:catzero} settles the CAT$(0)$ part of
\cite[Open Problem~4.8]{BRS}. It gives no information about the
biautomatic part: the rotation $A$ has infinite order, so $G$ is not
biautomatic \cite[Theorem~1.1(3)]{LM}. Up to $\simeq$, the upper bound in
Theorem~\ref{thm:main} is a case of the general bound for CAT$(0)$ groups;
Section~\ref{sec:upper} proves it directly from the presentation, without
using CAT$(0)$ geometry.

The lower bound depends on a distinction between the length of one
chosen conjugator and the length of every conjugator. We first compute
the entire centralizer of a suitable boundary word by keeping track of
the marked connecting path in an annulus. This reduces all possible
conjugators to a lattice coset together with an integer number of boundary
turns. Euclidean displacement controls the lattice part, and the number
of stable letters controls the boundary turns.
Bridson, Riley, and Sale also compute a centralizer in order to bound every
conjugator from below, for Stallings' group \cite[Theorem~4.14]{BRS}.
Bridson and Riley do the same for the first finitely presented groups shown
to have exponential conjugator length functions \cite[Section~9]{BR}; there
too, two lower bounds on word length are combined so that no conjugator
makes both small.

The proof is organized as follows. Section~\ref{sec:arithmetic} records the
Gaussian-integer coordinates and a word-length lower bound.
Section~\ref{sec:diagrams} proves the disk and annulus facts needed later.
Section~\ref{sec:lower} gives the explicit exponential lower bound.
Section~\ref{sec:upper} establishes the upper bound for arbitrary conjugate
pairs. Apart from the background identification of the group, all the
ingredients of the calculation are proved here. Where a lemma is a special
case of a known result, we say so.

\section{Gaussian coordinates and Euclidean displacement}\label{sec:arithmetic}

Let $\mathcal R=\Z[i]$. For $z=r+si\in\mathcal R$, put
\[
 X(z)=a^rb^s.
\]
Set
\begin{equation}\label{eq:pqalpha}
 p=2+i,\qquad q=2-i,\qquad
 \alpha=\frac pq=\frac{3+4i}{5}.
\end{equation}
Multiplication by $\alpha$ is the rotation $A_P$ of
\cite[Example~9.2]{LM}.
The two conjugation relations in \eqref{eq:presentation} are the cases
$z=1$ and $z=i$ of
\begin{equation}\label{eq:transport}
 tX(qz)t^{-1}=X(pz)\qquad(z\in\mathcal R).
\end{equation}
Since $a$ and $b$ commute, those two cases imply
\eqref{eq:transport} for every Gaussian integer $z$.
We use \eqref{eq:transport} as shorthand for a band of cells over the
original finite presentation, not as a change of generating set.

The following elementary identities will be useful:
\begin{equation}\label{eq:arithmetic}
 pq=5,\qquad |p|=|q|=\sqrt5,\qquad |\alpha|=1,
 \qquad (1+i)q-p=1.
\end{equation}
Here and below $|z|$ for a complex number is its Euclidean modulus.
The last identity says that $p$ and $q$ are relatively prime in
$\mathcal R$. Their powers are therefore relatively prime as well.
In particular, for $h\ge0$,
\begin{equation}\label{eq:divisibility}
 \alpha^{-h}z\in\mathcal R\ \Longleftrightarrow\ z\in p^h\mathcal R,
 \qquad
 \alpha^h z\in\mathcal R\ \Longleftrightarrow\ z\in q^h\mathcal R.
\end{equation}
For example, the first assertion follows by clearing the denominator
$p^h$ and using coprimality of $p^h,q^h$; the second is the same argument.

There is a homomorphism $\rho:G\to\operatorname{Isom}^+(\C)$ defined by
\begin{equation}\label{eq:affineaction}
 \rho(a)(z)=z+1,\qquad
 \rho(b)(z)=z+i,\qquad
 \rho(t)(z)=\alpha z.
\end{equation}
Indeed, conjugating translation by $qz$ by multiplication by $\alpha$
gives translation by $pz$, so all defining relations hold.
This is the affine action used in \cite[proof of Proposition~7.1]{LM}.
In particular $X(z)$ acts as translation by $z$, and hence
\[
 B:=\langle a,b\rangle=X(\mathcal R)\cong\Z^2.
\]

Write $\tau(g)=\rho(g)(0)$. Every letter $a^{\pm1}$ or $b^{\pm1}$ adds a
unit vector, possibly rotated by a power of $\alpha$, whereas
$t^{\pm1}$ fixes the origin. Thus every word representing $g$ gives
\begin{equation}\label{eq:displacement}
 |\tau(g)|\le |g|_S.
\end{equation}
Also, if $z=r+si$, then
\begin{equation}\label{eq:abelianlength}
 |z|\le |X(z)|_S\le |r|+|s|\le\sqrt2\,|z|.
\end{equation}

No nonzero power of $\alpha$ is $1$. Otherwise, for some $h\ge1$,
$p^h=q^h$, contradicting coprimality and the fact that $p$ is not a unit.
(That $A_P$ has infinite order is also noted in
\cite[Example~9.2]{LM}.) Consequently,
\begin{equation}\label{eq:smallrotation}
 |1-\alpha^h|\ge 5^{-|h|/2}\qquad(h\in\Z\setminus\{0\}).
\end{equation}
For $h>0$, this is the identity
$|1-\alpha^h|=|q^h-p^h|/|q|^h$ and the fact that a nonzero Gaussian
integer has modulus at least $1$. Negative $h$ give the same bound
because $|\alpha|=1$. This is the argument behind Liouville's inequality;
compare \cite[Proposition~1.13]{Wa}.

\section{Disk and annular diagram lemmas}\label{sec:diagrams}

We regard a word as a sequence of stable letters $t^{\pm1}$ and abelian
blocks $X(z)$. An abelian block is represented, when necessary, by
$a^{\operatorname{Re}z}b^{\operatorname{Im}z}$. A \emph{pinch} is a
subword
\begin{equation}\label{eq:pinches}
 tX(z)t^{-1}\quad(z\in q\mathcal R),
 \qquad\text{or}\qquad
 t^{-1}X(z)t\quad(z\in p\mathcal R).
\end{equation}
A word is \emph{$t$-reduced} if it contains no pinch. It is
\emph{cyclically $t$-reduced} if it contains no pinch when read cyclically,
combining adjacent abelian blocks across the chosen basepoint.

For clarity, we recall the diagram construction being used. An identity
in a presented group expresses a word in the free group as a product of
conjugates of relators. Gluing the corresponding relator cells along the
conjugating paths gives a disk diagram; conversely, reading the cells of
a disk diagram proves its boundary identity. If $c^{-1}Uc=V$, identifying
the two copies of the $c$-path in such a disk gives an annular diagram
with a marked connecting path labeled $c$. We orient the two boundary
loops compatibly, so that they read $U$ and $V$ in the same sense around
the hole. Cutting along a connecting path recovers the conjugacy
identity. Diagrams may be thickened at cut vertices, with degenerate
regions inserted, so that the bands below are embedded ribbons. These
operations do not change the labels as group elements.

Every noncommutator relator has two $t$-edges. Joining their midpoints
inside each cell and continuing through shared $t$-edges produces
\emph{$t$-bands}. These are the $t$-corridors of Bridson and Gersten
\cite{BG} and the $t$-annuli of \cite[Section~3.2]{BRS}.
A band has two sides labeled in $a,b$; by
\eqref{eq:transport}, its side vectors are $qz$ and $pz$, with the
appropriate orientation. Cells outside the bands are commutator cells.
We may minimize the number of cells containing $t$ among diagrams for
the specified boundary identity. An annulus is \emph{reduced} if it has
no contractible circular $t$-band.

The group $G$ is an HNN extension of $B$ with stable letter $t$ and
associated subgroups $X(q\mathcal R)$ and $X(p\mathcal R)$, and the next
three lemmas are largely known. Lemma~\ref{lem:disk} is Britton's
Lemma together with its consequence for reduced words. Parts (i) and (ii) of
Lemma~\ref{lem:annulus} are Collins' Lemma, and
Lemma~\ref{lem:abelianconjugacy}, apart from its bound on $|h|$, is the case
of Collins' Lemma for elements of the base group. Miller and Schupp
\cite{MS} gave geometric proofs of both results using diagrams. Part (iii)
of Lemma~\ref{lem:annulus} is the analogue of
\cite[Proposition~7.8]{Mi}, which treats a stable letter that commutes with
the associated subgroup. In a general HNN extension, the centralizer of an
element with no conjugate in the base is an infinite cyclic extension of a
subgroup of a conjugate of an associated subgroup
\cite[Theorem~1(ii)]{KS}. We include proofs because the later
sections use the marked connecting paths that the diagrams supply.

\begin{lemma}[Disk reduction]\label{lem:disk}
A $t$-reduced word containing a stable letter does not represent an
element of $B$. Any two $t$-reduced words representing the same element
have the same number of stable letters, with the same ordered sign
sequence. In particular, this number is a lower bound on the length
of every word representing the element.
\end{lemma}

\begin{proof}
First, a disk with a minimum number of $t$-cells has no circular
$t$-band. An innermost such band encloses only commutator cells.
Its inner side therefore has vector $0$, so its outer side also has
vector $0$. The band and its interior can be replaced by a diagram
using only commutator cells, reducing the number of $t$-cells.

Suppose a $t$-reduced word $W$ represents $X(z)\in B$. In a disk for
$WX(-z)$, every band has both endpoints on the $W$-part of the boundary.
An innermost band cuts off a subdiagram whose intervening boundary
segment contains only abelian letters. The two endpoint letters have
opposite signs, and the side vector lies in the subgroup specified in
\eqref{eq:pinches}. This exposes a pinch in $W$, a contradiction.

Now compare two $t$-reduced words $W,W'$ in a disk for $W(W')^{-1}$.
A band with both endpoints on either of these boundary subpaths would,
by the same innermost argument, expose a pinch in that word. Hence all
bands join the two subpaths. Disjoint bands preserve the order of their
endpoints. They therefore give a bijection of the stable letters,
preserving their signs when $W,W'$ are read in their original directions.
Finally, reducing any other representative removes stable letters in
pairs and ends at a $t$-reduced representative. Its initial number of
stable letters was at least the common reduced number.
\end{proof}

For $g\in G$, let $\tl(g)$ denote the number of stable letters in a
$t$-reduced representative. Lemma~\ref{lem:disk} shows that it is
well defined and that
\begin{equation}\label{eq:tlength}
 \tl(g)\le |g|_S.
\end{equation}

\begin{lemma}[Annular bands and connecting paths]\label{lem:annulus}
Suppose $U,V$ are cyclically $t$-reduced conjugate words.
\begin{enumerate}
\item If one boundary has positive $t$-length, so does the other.
Both have the same $t$-length, and a reduced annulus matches their
stable letters in cyclic order and with matching signs.
\item If their $t$-length is positive, suitable cyclic permutations of
$U,V$ are conjugate by an element of $B$.
\item Suppose $U=V$ has $m>0$ stable letters and its cyclic sign sequence
has no period smaller than $m$. Every element centralizing $U$ has the
form $X(z)U^j$, where $j\in\Z$ and $X(z)\in B\cap\Cent_G(U)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Remove contractible circular bands by the disk argument, so that the
annulus is reduced. A band with
both endpoints on one boundary cuts off a disk on one side. Choosing an
innermost such band in that disk exposes a cyclic pinch on that boundary.
Thus no such band occurs. If a boundary has a stable letter, its band
must join the two boundary components. This proves the first assertion
and rules out essential circular bands, since a circular band separating
the boundary components would have to cross a joining band.

All bands consequently join the boundaries. They divide the annulus
into gaps containing only commutator cells. A path across one gap has
an abelian label. Choosing its endpoints as boundary basepoints amounts
to cyclically permuting the boundary words, proving the second assertion.

For the third assertion, start with a centralizing annulus whose marked
connecting path represents the given centralizer element. Number the
stable letters on each boundary from the chosen basepoint. An
order-preserving cyclic matching is a shift of these indices. The shift
preserves the sign sequence; the hypothesis therefore forces it to be
zero modulo $m$. The gap containing the chosen outer basepoint thus
also contains the chosen inner basepoint, and it supplies a connecting
path $\delta$ with label $X(z)\in B$. Since both based boundary labels
are $U$, this label centralizes $U$.

Two paths between fixed basepoints of an annulus differ, up to homotopy
relative endpoints, by an integer number of turns around the annulus.
Under the diagram map, each full turn has label $U$. The original
marked path consequently has label $X(z)U^j$ for some $j\in\Z$.
The disk replacements used above preserve marked-path labels in $G$:
a path through a replaced disk is rerouted along a path with the same
endpoints and equal label, because the disk boundary is a relator
consequence. Thus the conclusion applies to the originally specified
centralizer element, not merely to some centralizer element.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.93,>=Stealth]
  \fill[black!2,even odd rule] (0,0) circle (2.1) (0,0) circle (1.05);
  \foreach \ang in {30,90,150,210,270,330}{
    \fill[blue!10] (\ang-3:1.05) -- (\ang-3:2.1)
      arc[start angle=\ang-3,end angle=\ang+3,radius=2.1]
      -- (\ang+3:1.05)
      arc[start angle=\ang+3,end angle=\ang-3,radius=1.05] -- cycle;
    \draw[blue!55!black] (\ang-3:1.05)--(\ang-3:2.1);
    \draw[blue!55!black] (\ang+3:1.05)--(\ang+3:2.1);
  }
  \draw[thick] (0,0) circle (2.1);
  \draw[thick] (0,0) circle (1.05);
  \foreach \ang in {30,90,150}{\node at (\ang:2.34) {$+$};}
  \foreach \ang in {210,270,330}{\node at (\ang:2.34) {$-$};}
  \draw[->,thick] (55:2.1) arc[start angle=55,end angle=73,radius=2.1];
  \draw[->,thick] (55:1.05) arc[start angle=55,end angle=80,radius=1.05];
  \draw[densely dashed,thick,red!60!black] (1.05,0)--(2.1,0);
  \fill (1.05,0) circle (1.5pt);
  \fill (2.1,0) circle (1.5pt);
  \node[above,inner sep=2pt] at (1.55,0.02) {\footnotesize$X(\lambda)$};
  \node at (0,0) {$u_3$};
  \node[align=left,anchor=west] at (2.7,0.9)
    {Matching signs force\\the same initial gap.};
  \node[align=left,anchor=west] at (2.7,-0.7)
    {A marked path differs from\\the gap path by full turns.};
\end{tikzpicture}
\caption{The band pattern in a centralizing annulus for
$u_3=t^3at^{-3}a$. Both boundary loops are read counterclockwise.
Abelian boundary arcs and commutator cells in the gaps are suppressed.}
\label{fig:annulus}
\end{figure}

We will also need the case of annuli with abelian boundary labels.

\begin{lemma}[Abelian boundary words]\label{lem:abelianconjugacy}
If $X(z)$ and $X(w)$ are conjugate and $z\ne0$, there is an integer $h$
such that they are conjugate by $t^h$ and
\[
 |h|\le 2\log_5|z|.
\]
If $z=0$, then $w=0$ and the identity is a conjugator.
\end{lemma}

\begin{proof}
There are no boundary $t$-edges, so all bands are circular. Remove the
contractible ones. The remaining bands are essential and nested.
Between consecutive bands, commutator cells preserve the abelian vector.
Each band transports that vector by $\alpha$ or $\alpha^{-1}$.
If two consecutive transports have opposite signs, their composite is
the identity; both bands and the intervening region may be replaced by
an abelian annulus with the same boundary vectors. A minimum-band
annulus therefore has all transports in the same direction.

If it has $r$ bands, the starting vector is divisible by $q^r$ or $p^r$,
by \eqref{eq:divisibility}. Since $z\ne0$, this implies
$|z|\ge5^{r/2}$. The monotone stack gives a conjugator $t^h$ with
$|h|=r$. If $z=0$, conjugacy forces $X(w)=1$, and injectivity of $X$
gives $w=0$.
\end{proof}

\section{Explicit conjugate pairs and the lower bound}\label{sec:lower}

For $k\ge1$, let
\begin{equation}\label{eq:uk}
 u_k=t^k a t^{-k}a.
\end{equation}
Since $1\notin p\mathcal R\cup q\mathcal R$, this word is cyclically
$t$-reduced and has $t$-length $2k$.

\begin{proposition}\label{prop:centralizer}
For every $k\ge1$,
\begin{equation}\label{eq:centralizer}
 \Cent_G(u_k)=X(p^k\mathcal R)\,\langle u_k\rangle.
\end{equation}
The two factors commute and intersect trivially. In particular, every
centralizer element has a unique expression $X(\lambda)u_k^m$ with
$\lambda\in p^k\mathcal R$ and $m\in\Z$.
\end{proposition}

\begin{proof}
The cyclic sign sequence of $u_k$ is $+^k-^k$. Its only sign changes
are at the two ends of these blocks. A shift preserving the sequence
must preserve the change from $-$ to $+$, so it is zero modulo $2k$.
Lemma~\ref{lem:annulus}(iii) therefore gives
$\Cent_G(u_k)=(B\cap\Cent_G(u_k))\langle u_k\rangle$.

It remains to compute the first factor. Suppose $X(\lambda)$ centralizes
$u_k$, and compare
$X(-\lambda)u_kX(\lambda)$ with $u_k$ in a disk diagram. Both words are
$t$-reduced, so Lemma~\ref{lem:disk} matches their stable letters in
order. Passing the abelian connecting label through the initial $k$
positive bands requires the successive labels
\[
 \lambda,\quad \frac qp\lambda,\quad\ldots,\quad
 \left(\frac qp\right)^k\lambda
\]
to be integral, with the required $p$-divisibility before each crossing.
This is equivalent to $\lambda\in p^k\mathcal R$.
Conversely, if $\lambda=p^kz$, then
\[
 t^{-k}X(\lambda)t^k=X(q^kz).
\]
This element commutes with $a$, and the subsequent $k$ bands transport
it back. Hence $X(\lambda)$ commutes with $u_k$.
This proves \eqref{eq:centralizer}.

Finally, $u_k^m$ is $t$-reduced with $2k|m|$ stable letters when $m\ne0$.
It cannot belong to $B$ by Lemma~\ref{lem:disk}. The intersection is
therefore trivial, proving uniqueness.
\end{proof}

From now on let $k\ge2$ be even, and set
\begin{equation}\label{eq:skvk}
 s_k=(a^{-1}t)^k,\qquad v_k=s_k a s_k^{-1}a.
\end{equation}
The displayed representatives give
\begin{equation}\label{eq:boundarylength}
 |u_k|_S+|v_k|_S\le (2k+2)+(4k+2)=6k+4.
\end{equation}

\begin{lemma}\label{lem:explicitconjugacy}
Define
\begin{equation}\label{eq:zj}
 z_j=\frac{p^{k-j}q^j+1+2i}{2}\qquad(0\le j\le k).
\end{equation}
Then $z_j\in\mathcal R$ for all $j$, and
\begin{equation}\label{eq:explicitconjugacy}
 s_k=X(-z_0)t^kX(z_k),\qquad
 v_k=X(-z_0)u_kX(z_0).
\end{equation}
\end{lemma}

\begin{proof}
Modulo $2\mathcal R$, both $p$ and $q$ equal $i$. Since $k$ is even,
$p^{k-j}q^j\equiv i^k\equiv1\pmod{2\mathcal R}$.
This proves that \eqref{eq:zj} is integral.
For $j<k$, the numerator defining $2z_{j+1}$ is divisible by $q$,
because $1+2i=iq$. As $2$ and $q$ are relatively prime, it follows that
$z_{j+1}\in q\mathcal R$.
Furthermore,
\[
 \alpha(1+2i)=-1+2i,
 \qquad
 \alpha z_{j+1}=z_j-1.
\]
Thus each instance of \eqref{eq:transport} gives
\begin{equation}\label{eq:onestep}
 X(-z_j)tX(z_{j+1})=a^{-1}t.
\end{equation}
Multiplying these identities for $j=0,\ldots,k-1$ cancels the
intermediate $X(z_j)$ factors and proves the first equality in
\eqref{eq:explicitconjugacy}. For the second, substitute this expression
for $s_k$ into $s_kas_k^{-1}a$ and use the fact that $X(z_k)$ and
$X(z_0)$ commute with $a$.
\end{proof}

Identity \eqref{eq:onestep} gives an explicit construction of the
conjugating annulus by stacking bands. The long side label $X(z_0)$
is not being asserted to be shortest; the next proposition treats
every possible connecting path.

\begin{proposition}\label{prop:lower}
For even $k\ge2$, every $c\in G$ with $c^{-1}u_kc=v_k$ satisfies
\begin{equation}\label{eq:lowerk}
 |c|_S\ge\frac{5^{k/2}-\sqrt5}{4}.
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:explicitconjugacy}, the element $cX(-z_0)$ centralizes
$u_k$. Proposition~\ref{prop:centralizer} therefore gives
\begin{equation}\label{eq:allconjugators}
 c=X(\lambda)u_k^mX(z_0),\qquad
 \lambda\in p^k\mathcal R,\quad m\in\Z.
\end{equation}
For $m\ne0$ this expression is $t$-reduced, with $2k|m|$ stable
letters: the only possible internal pinches would have intermediate
abelian label $a$ or $a^{-1}$, and neither label lies in the required
subgroup. Multiplication by the outside abelian factors introduces no
new internal pinch. Thus, also when $m=0$,
\begin{equation}\label{eq:turncost}
 2k|m|\le\tl(c)\le |c|_S.
\end{equation}

The affine image of $u_k$ is translation by
\[
 D_k=1+\alpha^k,\qquad |D_k|\le2.
\]
All factors in \eqref{eq:allconjugators} have trivial linear part, so
\begin{equation}\label{eq:conjdisplacement}
 \tau(c)=\lambda+mD_k+z_0.
\end{equation}
Put $R_k=\dist(z_0,p^k\mathcal R)$. From
\eqref{eq:displacement}, \eqref{eq:turncost}, and
\eqref{eq:conjdisplacement},
\begin{align}
 R_k&\le |z_0+\lambda|\nonumber\\
    &\le |\tau(c)|+|m|\,|D_k|\nonumber\\
    &\le |c|_S+2|m|
     \le (1+1/k)|c|_S\le2|c|_S.\label{eq:radiusbound}
\end{align}
On the other hand,
\[
 z_0=\frac{p^k}{2}+\frac{1+2i}{2}.
\]
Multiplication by $p^k$ is a Euclidean similarity. Since
$\dist(1/2,\mathcal R)=1/2$, we have
\[
 \dist\left(\frac{p^k}{2},p^k\mathcal R\right)=\frac{5^{k/2}}2.
\]
Distance to a set is a $1$-Lipschitz function. Therefore
\begin{equation}\label{eq:latticedistance}
 R_k\ge\frac{5^{k/2}}2-\frac{|1+2i|}{2}
     =\frac{5^{k/2}-\sqrt5}{2}.
\end{equation}
Combining \eqref{eq:radiusbound} and \eqref{eq:latticedistance} proves
\eqref{eq:lowerk}.
\end{proof}

Taking $k=2r$ in \eqref{eq:boundarylength} and
Proposition~\ref{prop:lower} proves the first inequality in
\eqref{eq:mainbounds}.

\section{An upper bound for arbitrary conjugate pairs}\label{sec:upper}

We now control the length of a connecting path in an arbitrary conjugacy
annulus. We turn conjugacy into a system of linear equations in integral
unknowns and bound a small solution, as Bridson and Riley do for two-step
nilpotent groups \cite{BR2}. Two preliminary reductions make the
quantitative argument transparent.

For a word
$W=X(z_0)t^{\varepsilon_1}X(z_1)\cdots t^{\varepsilon_m}X(z_m)$,
define its \emph{weighted length} by
\[
 \wt(W)=m+\sum_{j=0}^m|z_j|.
\]
Its representative obtained by writing each block as $a^rb^s$ has
ordinary length at most $\sqrt2\,\wt(W)$.

\begin{lemma}[Quantitative cyclic reduction]\label{lem:cyclicreduction}
A word of ordinary length at most $n$ is conjugate to a cyclically
$t$-reduced word of weighted length at most $n$. A conjugator realizing
this reduction can be chosen with length at most $C_0n^2$, for an
absolute constant $C_0$.
\end{lemma}

\begin{proof}
Combine adjacent abelian blocks and remove pinches. Combining blocks
does not increase their total Euclidean norm. Removing a pinch replaces
its block vector $z$ by $\alpha z$ or $\alpha^{-1}z$, preserving its
norm and deleting two stable letters. Thus weighted length never
increases.

If a cyclic pinch remains, change the basepoint at a block boundary so
that this pinch becomes an ordinary pinch, and remove it. Such a change
is conjugation by a prefix of the current representative, of length at
most $\sqrt2 n$. The cut can be made between a stable letter and an
abelian block, so no block needs to be split; combining the two blocks
that meet at the old basepoint again cannot increase weight.
Each such step removes two stable letters. There are at most $n$
steps, including an initial basepoint adjustment if needed. The sum of
their conjugator lengths is therefore bounded by $C_0n^2$.
\end{proof}

\begin{lemma}[Equations around an annulus]\label{lem:equations}
Let
\[
 U=t^{\varepsilon_1}X(u_1)\cdots t^{\varepsilon_m}X(u_m),
 \qquad
 V=t^{\varepsilon_1}X(v_1)\cdots t^{\varepsilon_m}X(v_m),
\]
where $m\ge1$ and $\varepsilon_j\in\{1,-1\}$. Suppose these are
cyclically $t$-reduced and that an annular band matching aligns the
displayed stable letters. Put $D_+=p\mathcal R$ and $D_-=q\mathcal R$.
Then an abelian connecting label $X(z_0)$ is described by a sequence
$z_0,\ldots,z_m\in\mathcal R$ satisfying
\begin{equation}\label{eq:recurrence}
 \begin{split}
 z_{j-1}&\in D_{\varepsilon_j},\\
 z_j&=\alpha^{-\varepsilon_j}z_{j-1}+v_j-u_j
       \qquad(1\le j\le m),\\
 z_m&=z_0.
 \end{split}
\end{equation}
Conversely, such a sequence constructs an annulus proving
$X(-z_0)UX(z_0)=V$.
\end{lemma}

\begin{proof}
The label at the left side of a positive band must lie in $p\mathcal R$
when moved to the right of $t$, and it then becomes
$\alpha^{-1}z_{j-1}$. For a negative band the corresponding subgroup
is $q\mathcal R$ and the transport is multiplication by $\alpha$.
In either case, the equality across the band and the following abelian
region is
\[
 X(-z_{j-1})t^{\varepsilon_j}X(u_j)X(z_j)
       =t^{\varepsilon_j}X(v_j).
\]
Using commutativity of $B$ gives exactly \eqref{eq:recurrence}.
An actual annulus supplies these side labels. Conversely, stacking
these identities and using $z_m=z_0$ constructs the required annulus.
\end{proof}

\begin{proposition}\label{prop:upper}
There is a constant $C>0$ such that $\CLF_G(n)\le C5^n$ for every
$n\ge1$.
\end{proposition}

\begin{proof}
Choose representatives of a conjugate pair with total length at most
$n$. Apply Lemma~\ref{lem:cyclicreduction} to both. This costs a total
conjugator length $O(n^2)$, and the two resulting cores have total
weighted length at most $n$.

If one core lies in $B$, the other does also by
Lemma~\ref{lem:annulus}(i). Lemma~\ref{lem:abelianconjugacy} gives a
conjugator of length $O(\log(n+1))$, or the identity when both cores
are trivial. This case is covered by the stated bound.

Otherwise the cores have the same positive $t$-length $m\le n$.
By Lemma~\ref{lem:annulus}(ii), cyclically permute them so that their
band matching has an abelian connecting path and their initial letters
are matching stable letters. These permutations cost $O(n)$ in
conjugator length. Write the resulting words as in
Lemma~\ref{lem:equations}. Their abelian blocks satisfy
\begin{equation}\label{eq:weightsum}
 \sum_{j=1}^m(|u_j|+|v_j|)\le n.
\end{equation}
There is at least one solution of \eqref{eq:recurrence}, because the
annulus supplies one. We bound a solution without discarding its
divisibility conditions.

Put
\[
 h_j=-\sum_{\nu=1}^j\varepsilon_\nu,\qquad h_0=0.
\]
Iterating the recurrence yields
\[
 z_j=\alpha^{h_j}z_0+e_j,
 \qquad
 |e_j|\le\sum_{\nu=1}^j|v_\nu-u_\nu|\le n,
\]
because $|\alpha|=1$. The closing condition is therefore
\begin{equation}\label{eq:closing}
 (1-\alpha^{h_m})z_0=e_m.
\end{equation}
Sale solves equations of the same form, $(\mathrm{Id}-\varphi)x=y$, to bound
twisted conjugators in free abelian and abelian-by-cyclic groups
\cite[Example~2.1 and Proposition~4.6]{Sa}.

If $h_m\ne0$, \eqref{eq:smallrotation} and $|h_m|\le m\le n$ give
\begin{equation}\label{eq:nonzeroheightbound}
 |z_0|\le n\,5^{|h_m|/2}\le n\,5^{n/2}.
\end{equation}
This bounds the existing admissible solution itself, so all side-label
conditions remain satisfied.

Suppose instead that $h_m=0$. Starting with any admissible solution,
replace $z_0$ by $z_0+5^mw$, where $w\in\mathcal R$, and propagate
the recurrence. The change in the $j$th label is
\begin{equation}\label{eq:periodchange}
 \delta_j=\alpha^{h_j}5^mw
          =p^{m+h_j}q^{m-h_j}w.
\end{equation}
Since $|h_j|\le j$, every $\delta_j$ is integral. Before the $j$th
crossing, both exponents in
\[
 \delta_{j-1}=p^{m+h_{j-1}}q^{m-h_{j-1}}w
\]
are at least $m-(j-1)\ge1$. Thus $\delta_{j-1}$ belongs to both
$p\mathcal R$ and $q\mathcal R$, preserving whichever divisibility
condition is required. Finally $\delta_m=\delta_0$ because $h_m=0$,
so closure is preserved as well.

We may consequently reduce $z_0$ modulo the square lattice
$5^m\mathcal R$. Choose a representative whose real and imaginary
parts have absolute value at most $5^m/2$. Then
\begin{equation}\label{eq:zeroheightbound}
 |X(z_0)|_S\le |\operatorname{Re}z_0|+
                   |\operatorname{Im}z_0|\le5^m\le5^n.
\end{equation}

In the nonzero-height case, \eqref{eq:abelianlength} and
\eqref{eq:nonzeroheightbound} instead give
$|X(z_0)|_S\le\sqrt2 n5^{n/2}$. Adding the $O(n^2)$ cyclic-reduction
cost and the $O(n)$ cyclic-permutation cost gives, for a fixed constant
$C$ and every pair under consideration,
\[
 \operatorname{cl}_S(u,v)
 \le C_1n^2+C_2n5^{n/2}+5^n\le C5^n.\qedhere
\]
\end{proof}

Propositions~\ref{prop:lower} and \ref{prop:upper} prove
Theorem~\ref{thm:main}. Indeed, the explicit lower bound along
$n=12r+4$, together with monotonicity of $\CLF_G$, yields an exponential
lower bound after linear rescaling; the upper bound is already
exponential.

\begin{remark}
The lower-bound mechanism is visible entirely in the annulus.
A stack of $k$ positive bands forces an abelian connecting label into
a coset of $p^k\mathcal R$, whose Euclidean scale is $5^{k/2}$.
The boundary words in \eqref{eq:uk} and \eqref{eq:skvk} have length
$O(k)$, and their coset lies far from that lattice.
Changing the connecting path by full turns adds $mD_k$ to its Euclidean
displacement, but forces $2k|m|$ stable letters. Inequality
\eqref{eq:radiusbound} expresses the resulting obstruction to a short
conjugator. Preservation of Euclidean length by individual bands does
not remove this integral divisibility obstruction.
\end{remark}

\end{document}